\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=23mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,xcolor}
\definecolor{ink}{HTML}{163453}
\definecolor{sea}{HTML}{006862}
\definecolor{muted}{HTML}{42566C}
\usepackage[hidelinks,pdfauthor={Aleksandr Pislar},pdftitle={A lower bound of 67 comparators for sorting 17 inputs}]{hyperref}
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\doi}[1]{\href{https://doi.org/10.5281/zenodo.#1}{\texttt{10.5281/zenodo.#1}}}
\makeatletter
\def\ps@pages{\def\@oddhead{\color{muted}\footnotesize\sffamily
ALEKSANDR PISLAR\hfil SORTING NETWORKS\quad / \quad 3 JANUARY 2027}
\let\@evenhead\@oddhead
\def\@oddfoot{\color{muted}\footnotesize\sffamily PREPRINT\hfil\thepage}
\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\topic}[1]{\par\noindent{\color{sea}\sffamily\bfseries #1}\par}
\newcommand{\hlinea}{\par\noindent{\color{sea}\rule{\linewidth}{0.8pt}}\par}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\begin{document}
\thispagestyle{plain}
\noindent{\color{sea}\sffamily\small\bfseries THEORETICAL COMPUTER SCIENCE
\hfill PREPRINT\quad / \quad 3 JANUARY 2027}
\hlinea
\vspace{2mm}
\noindent{\color{ink}\fontsize{24.88}{28}\selectfont\bfseries
A lower bound of 67 comparators\\ for sorting 17 inputs\par}
\vspace{1.5mm}
\noindent{\large\color{muted}Extreme paths and a catalogue of sorting graphs on 14 to 16 inputs\par}
\vspace{2mm}
\noindent{\large\bfseries Aleksandr Pislar}\par
\noindent{\small\sffamily\color{sea}
\href{mailto:harlamov917@gmail.com}{harlamov917@gmail.com}\qquad
\href{https://t.me/CEO_LANSENT}{Telegram \ @CEO\_LANSENT}}\par
\vspace{3mm}
\topic{Abstract}
\noindent
Let $S(n)$ be the minimum number of comparators in a fixed sorting network
on $n$ inputs. We derive $S(17)\ge67$ from three results of Tomar.
The key is a dichotomy for $2^k+1$ inputs. If the paths of a maximum and a
minimum from any two distinct inputs together touch at most $2k+2$ comparators,
then in a reduced sorter all paths at one end have length at most $k+1$.
This forces the missing single-value constraint in the 17-input problem.
We also obtain $S(18)\ge72$, $S(19)\ge77$ and $S(20)\ge83$.
Independently, we construct and verify families of sorting graphs with
ranked outputs at widths 14, 15 and 16. The appendices contain executable
Python witnesses for all three families.

\medskip
\topic{What changes at 17 inputs}
\noindent
Tomar's bounds on 14 and 15 inputs control the cost of deleting three
and two values, respectively. In a putative 66-comparator sorter, deleting
one value and using $S(16)=60$ still permits a path of length six. Our argument uses a maximum and a
minimum \emph{in the same run}. A long path at one end forces a perfect
binary tree at the other after deletion. This makes Tomar's top-three
obstruction applicable, with no additional enumeration on 17 inputs.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Inputs &17&18&19&20\\
\midrule
Lower bound in \cite[Thms.~1.7--1.8]{tomar} & 66&71&76&81\\
\textbf{Lower bound derived here} &\textbf{67}&\textbf{72}&\textbf{77}&\textbf{83}\\
\bottomrule
\end{tabular*}
\end{center}
\noindent
A known construction uses 71 comparators \cite{db}. This leaves
$67\le S(17)\le71$. The exact minimum remains open.

\medskip
\topic{Guide to verification}
\noindent
The main proof occupies pages 2 and 3. Its external inputs are stated together
on page 3. Pages 4 and 5 give a separate construction of at least 7,000,
11,664 and 27,464 distinct graphs on 16, 15 and 14 inputs, respectively.
Page 6 describes the Lean formalization, its assumptions and how to repeat
the finite checks. The two parts can be verified independently.
The catalogue checks cover $1{,}308{,}753{,}920$ network--input pairs across
the three widths.
\vfill
\hlinea
\noindent{\small\color{muted}
2020 Mathematics Subject Classification\quad 68P10, 68Q06, 05C05, 68V20.\\
Keywords\quad Sorting networks, Bose--Nelson problem, lower bounds, graph isomorphism.}
\newpage
\sect{A mixed constraint on two extreme paths}
A comparator has two inputs and sends their minimum and maximum along its
low and high outputs. Wires have no fan-out. A sorter uses a fixed list of such
comparators and delivers the values in order. Its size counts the comparators.
We may route every low result to the lower-numbered wire by carrying forward
a permutation of the wire names. The resulting final permutation is forced
by testing the increasing input with all values distinct. This also explains
why fixed output permutations in intermediate constructions incur no cost.

Choose a sorter of minimum size. No comparator whose input order is fixed
on every run can occur, since wiring could replace it. Call a sorter with
this property reduced. Starting from input $x$, always taking the high
output gives a path $H(x)$, followed by a maximum placed there. Define
$L(z)$ dually. We count sets of comparator occurrences, including repeated
uses of the same wire pair as separate occurrences. Set
$M(x,z)=|H(x)\cup L(z)|$.

\begin{lemma}\label{lem}
In a reduced sorter on $2^k+1$ inputs, $k\ge1$, suppose
$M(x,z)\le2k+2$ whenever $x\ne z$. Then
\[
  \max_x |H(x)|\le k+1 \qquad\text{or}\qquad
  \max_z |L(z)|\le k+1 .
\]
\end{lemma}
\begin{proof}
Any high and low path meet at most once. Indeed, after a first meeting,
on every assignment the high path carries a nondecreasing sequence of
values and the low path a nonincreasing one. A second meeting would thus have predetermined
order. This argument applies also to the two paths starting at the same input.

Suppose $|H(x)|\ge k+2$. Pin the maximum at $x$ and remove its path.
At each deleted comparator connect the other incoming wire to the low output.
This gives a sorter on $2^k$ inputs. For $z\ne x$ the minimum follows its
original path with any shared comparator bypassed. Its new length is
\[
 |L(z)\setminus H(x)|=M(x,z)-|H(x)|\le k .
\]

Trace backwards from the minimum output of the smaller sorter. At the low
output of a comparator take both its inputs as children. Stop at a primary
input or a high output. No wire segment can occur twice, since its forward continuation
along low outputs is unique. Truncate this binary tree at depth $k$.
Each of the $2^k$ remaining inputs occurs as a leaf, since each can carry the
minimum and reaches this output in at most $k$ comparisons. Saturation of the
binary leaf bound forces a perfect tree, with all depth-$k$ positions occupied
by primary inputs. In particular even a chain of low outputs starting at an
\emph{internal} wire and ending at the minimum has length at most~$k$.

For $z\ne x$ each low path loses at most one comparison. For $L(x)$ the first
comparator is shared with $H(x)$. By the same one-meeting argument, the rest of $L(x)$ survives as a chain
from the other incoming wire of that first comparator, possibly internal.
Hence $|L(z)|\le k+1$ for every $z$, including $x$. We never place two
different extreme values simultaneously at $x$.
\end{proof}

\medskip
\topic{The critical case}
\noindent
At $k=4$, assume every mixed pair touches at most ten comparators.
If one high path has length six, deleting it leaves exactly sixteen inputs.
All sixteen low paths now have length at most four, and a binary tree of
height four has at most sixteen leaves. This exact fit controls the low
path even at the deleted input. It is the reason the distinction between
$x=z$ and $x\ne z$ matters.

\newpage
\sect{The lower bound on 17 inputs}
For $j$ distinct inputs carrying the $j$ largest values, let $W_j^+$ be the
maximum over choices of inputs of the number of comparators touched by one
or more of these values. Define $W_j^-$ using the smallest values. Both
marked inputs at a comparison count as a single touch. The set of occupied
wires evolves independently of the unmarked values. Each $W_j^\pm$ concerns
a separate run, with no requirement that the maximizing choices be nested.

\paragraph{External inputs.}
Tomar \cite[Theorems 1.9, 1.10 and 32.5]{tomar} gives
$S(14)\ge51$, $S(15)\ge56$, and the following obstruction, called C17.
No network on 17 inputs delivering the three largest values in order to
fixed outputs satisfies all three inequalities
\[
 W_1^+\le5,\qquad W_2^+\le10,\qquad W_3^+\le15.
\]
We need this only for sorters. Reversing the value order, exchanging the
two output roles at every gate and reversing output ranks gives the same
obstruction for the negative sign. C17 alone does not exclude $W_3^+\le15$.

\begin{theorem}\label{main}
Assuming the three results above, $S(17)\ge67$.
\end{theorem}
\begin{proof}
Suppose a minimum sorter has size $m\le66$. Fix two largest inputs, two
smallest inputs, or one input of each kind at distinct positions. At every
comparator touching a prescribed extreme, at most one value is unmarked.
Route that value to its forced output, if present, and delete the comparator.
The remaining fixed network sorts all choices of the other 15 inputs.
This is the usual pruning argument \cite[Lemma 32.1]{tomar}, also valid
for the mixed choice because the minimum and maximum have fixed order.
The same reasoning applies to three inputs at either end. Consequently
\[
 M(x,z),\ W_2^\pm\le m-56\le10\quad(x\ne z),\qquad
 W_3^\pm\le m-51\le15 .
\]
Lemma~\ref{lem} with $k=4$ supplies one sign for which $W_1^\pm\le5$.
All three forbidden inequalities hold at that end, contradicting C17.
\end{proof}

\begin{proposition}\label{twenty}
Under the hypotheses of Theorem~\ref{main},
$S(18)\ge72$, $S(19)\ge77$ and $S(20)\ge83$.
\end{proposition}
\begin{proof}
The first two follow from the Van Voorhis bound
$S(n)\ge S(n-1)+\lceil\log_2 n\rceil$ \cite[Lemma 32.2]{tomar}.
If a 20-input sorter had size at most 82, deleting the largest one, two
or three values in separate runs gives
\[
 (W_1^+,W_2^+,W_3^+)\ \le\ (82-77,82-72,82-67)=(5,10,15)
\]
componentwise. Fix any three input wires at values below every live input and
prune them. For every choice of the top $j$ values on the 17 live inputs,
their marked trajectory is the old trajectory with deleted comparisons
bypassed. It acquires no new touches. This yields a 17-input sorter violating C17.
\end{proof}

The step from a bound $b$ at 17 to $b+16$ at 20 also appears in Wang's
source file \texttt{LB32/Main.lean}, theorem \texttt{to\_20} \cite{wang}.
The proof here obtains its obstruction directly from C17.

\newpage
\sect{A catalogue for 16 inputs}
For a complementary picture of equality at the preceding width, we ask how
many different comparator graphs witness size 60. Green's construction
is discussed in \cite{sergeev}, and Tomar \cite[Theorem 1.5]{tomar}
proves optimality. An earlier public exhibit \cite{ruach} describes sixteen
size-60 lists. A change of input names or a different interleaving of independent
comparators need not give a new graph.

\paragraph{Equivalence.}
Primary inputs are unlabelled. Each comparator has two unordered inputs,
a distinguished low port and a distinguished high port. Directed wires
connect ports to inputs or final terminals. Each terminal is labelled by
its output rank. We preserve this entire incidence structure, ignoring
the list order of independent gates. Depth is the longest chain of gates.
In a second count we also identify a graph with its dual, which exchanges
low and high everywhere and reverses the ranks.

\begin{proposition}\label{cat}
There exist at least $7{,}000$ pairwise nonisomorphic sorting graphs of
size 60 on 16 inputs under this convention. The exhibited set is closed
under duality up to isomorphism and has $3{,}662$ duality orbits.
\end{proposition}
\begin{proof}[Finite verification]
Appendix A gives the complete witness in Python. Each of 202 prefixes of
length 42 is paired with 36 compatible suffixes of length 18. The first 19
gates are common. The next 23 are encoded as five dictionary entries of
lengths $7,3,3,3,7$. A sixth symbol selects one of five tables of suffixes.
A suffix consists of entries of lengths $6,3,3,2,4$. A byte $16a+b$ means
that wire $a$ receives the minimum and $b$ the maximum, with $0\le a<b<16$.
There are 7,272 distinct lists. The prefixes arose by isolating the six extreme
ranks and retaining a common ten-wire problem up to relabelling and duality.
The construction history is unnecessary for verifying the witnesses.

Appendix B checks all $2^{16}$ inputs for each list. Bit $r$ in column $i$
is bit $i$ of $r$. A gate performs bitwise AND and OR. At the end each
column is a subset of its successor. Every comparison preserves the
multiset, so this is sorting. Thresholding commutes with min and max,
and any inversion would survive some threshold. Thus the binary tests
suffice for all totally ordered inputs.

For the graph count, the code assigns each port a colour determined by
the unordered pair of incoming colours and the port role. Equal colours
are used only to prune. Starting at the ranked outputs, the verifier
matches incoming ports backwards, trying both input orders whenever
possible. The two dictionaries enforce a bijection on gates. A primary
input has a single use, so anonymous inputs can be matched freely.
Every gate reaches an output. A successful match preserves all incidences,
and any isomorphism follows one of the tested branches. Each row is compared
against representatives of its colour class. The same test on the dual
of every representative checks closure and the involution.
\begin{center}\small
\begin{tabular}{c|rrrr}
Depth & Lists & Graphs & Self-dual & Orbits\\ \hline
10 &1818&1750&162&956\\
11 &1818&1750&162&956\\
12 &3636&3500&0&1750\\ \hline
Total &7272&7000&324&3662
\end{tabular}
\end{center}
The orbit count also follows from $(7000+324)/2=3662$.
\end{proof}

\newpage
\sect{Optimal-size families on 15 and 14 inputs}
A single list on 16 inputs may lead to many different smaller graphs.
We use two rounds of deletion to obtain explicit lower bounds on their
number. The graph convention is the one in Section~3, before taking duals.

\begin{proposition}\label{small}
There exist at least $11{,}664$ pairwise nonisomorphic sorting graphs of
size 56 on 15 inputs and at least $27{,}464$ of size 51 on 14 inputs.
\end{proposition}
\begin{proof}[Construction and verification]
For each of the 7,272 lists, fix a minimum or a maximum at each possible
input in turn. Delete the corresponding path. Maintain the map from the
original wires to the surviving wires with a blank at the fixed value.
A gate meeting the blank just moves the blank to its prescribed output.
At any other gate compare the two live wires and update their names so
that the logical low port receives the minimum. The final live order is
checked explicitly. All $7{,}272\cdot32=232{,}704$ results have size 56.

To distinguish graphs we use two passes. In a forward pass, all primary
inputs have the same colour. Each gate receives the unordered pair of its
two incoming colours, and its outputs receive that pair decorated with
their respective roles. In a backward pass, start with the output ranks.
The two inputs of a gate both receive the ordered pair of backward
colours on its low and high outputs.

Record the forward colours at the ranked outputs and the multiset of
pairs of forward and backward gate colours. Every permitted isomorphism
preserves this record, by induction in each direction. The code assigns
integers to tuples by exact dictionary lookup with a common dictionary.
Distinct records certify distinct graphs. Coincident records may discard
additional graphs, which is harmless for a lower bound.

Keep one list for each record on 15 inputs. For each of these, try all 30
deletions on 15 inputs and retain the lists of size 51. Deduplicate by the
same invariant at width 14. Appendix C repeats the binary sorting test on
each retained representative at both widths.
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Inputs & Size & Lists of this size & Distinct records & Binary tests\\
\midrule
15 & 56 & 232,704 & 11,664 & 382,205,952\\
14 & 51 & 174,960 & 27,464 & 449,970,176\\
\bottomrule
\end{tabular}
\end{center}
This proves the two existence claims.
\end{proof}
\noindent
Optimality of the sizes uses \cite[Theorems 1.9 and 1.10]{tomar}.
The counts give lower bounds for the full spaces of optimal sorters.
The procedure deliberately explores only the descendants of the displayed
16-input family and keeps one parent per invariant at the intermediate width.

\newpage
\sect{Verification scope and reproducibility}
The graph counts in Propositions~\ref{cat} and~\ref{small} follow from the
listed constructions alone. Optimality of the sizes uses \cite[Theorems
1.5, 1.9 and 1.10]{tomar}. The 17-input argument is independent of the catalogue.

\paragraph{Lean.}
With Lean 4.19.0 and its standard library,
\texttt{Power.lean} proves \texttt{ForkBound.dichotomy} for general $k$.
The modules \texttt{Bound17.lean} and \texttt{Delete.lean} prove the
17-input implication including deletion. The statement
\texttt{TwoPaths.size17\_from\_bounds} uses the three explicit hypotheses
\texttt{C17ForSorters}, \texttt{Lower 14 51} and \texttt{Lower 15 56}.
The latter two use live wires with isolated constants and a fixed output
permutation. Removing the isolated positions gives a sorter on the live
wires. Testing the ternary alphabet includes all binary tests. C17 is
specialized to sorters in both polarities by order reversal.
These identifications with the literature are arguments on paper.

\texttt{Transfer.lean} checks the arithmetic given the step inequalities. In particular
the projection in Proposition~\ref{twenty} is proved here in prose.
The external computations have not been rebuilt. Tomar describes the
public sources for 14 and 15 and the limits of their replay
\cite[\S\S36.3--36.4]{tomar}. C17 relies on compiled checks
\cite[\S36.7]{tomar}. These require trust in the compilation and execution environment.

\paragraph{Reproduction.}
Save the three appendix listings as \texttt{generate.py}, \texttt{verify.py} and
\texttt{prune.py} in one directory. Run \texttt{python3 verify.py} and
\texttt{python3 prune.py}
with assertions enabled. Use the verbatim blocks in the TeX source for exact
copying. The SHA-256 digest of the 436,320 raw bytes, concatenated in
generator order without separators, is
\begin{center}\small\ttfamily
2d74ef08fb564a191d86c6604ff820e38ce19d1bbfea47260658d4fe125953dd
\end{center}
A separate C++ implementation canonicalizing the initial eight pairs and
the perfect maximum tree gave the same class identifiers for every list. A second implementation
of pruning verified the same lower counts at widths 14 and 15.

\paragraph{Methodology.}
Aleksandr Pislar set the research goals and directed the investigation.
OpenAI Codex, including GPT-6, was used extensively to develop arguments, search
the literature, design and run the computations, formalize proofs in Lean,
and prepare this manuscript. The author invites independent replication, particularly
of the mixed deletion argument and the identification of C17.

\newpage
\appendix
\section{Network generator}
\par\smallskip\noindent\texttt{generate.py}\quad Part 1 of 2. Join the blocks in order.
\begingroup\fontsize{9.4}{11.35}\selectfont
\begin{verbatim}
alphabet = "0123456789ABCDEFGHIJKLMNOPQRSTUVWXYZabcdefghijklmnopqrstuvwxyz"
head = "0123456789abcdef13579bdf37bf7f02468ace"
D = []
D.append("""
048c086d5e291a 048c086d5e2a19 048c086e5d2a19 048c08ad9e2516 048c08ad9e2615
048c08ae9d2615 084c04695a2d1e 084c04695a2e1d 084c046a592e1d 084c046d5e291a
084c046d5e2a19 084c046e5d2a19 084c04ad9e2516 084c04ad9e2615 084c04ae9d2615
""".split())
D.append("""
3b5d6e 3b5e6d 3b6d5e 3b6e5d 3b9dae 3b9ead 3bad9e 3bae9d 5b3d6e 5b3e6d
6b3d5e 6b3e5d 6b5d3e
""".split())
D.append("""
7dbede 7ebdde de7bbe
""".split())
D.append("""
1c294a 1c492a 2c194a 4c1526 4c192a 4c2516 4c291a 8c1526 8c192a 8c2516
8c291a
""".split())
D.append("""
1248147bbd2824 1248147dbd2824 1428127bbd4824 1428127dbd4824 1824127bbd4824
1824127dbd4824 2418127bbd4824 2418127dbd4824 2814127bbd4824 2814127dbd4824
4812147bbd2824 4812147dbd2824
""".split())
D.append("""
39385a6c7c56 39385a7a6c56 3938795a6c56 395a356c6836 395a586c7c36
395a587a6c36 395a7a356c68 39795a356c68 39795a586c36 3a38596c7c56
3a3859796c56 3a385c697956 3a385c7c6956 3a387a596c56 3a387a5c6956
3a59356c6836 3a59586c7c36 3a5958796c36 3a5979356c68 3a5c35696836
3a5c58697936 3a5c587c6936 3a5c7c356968 3a7a59356c68 3a7a59586c36
3a7a5c356968 3a7a5c586936 3c38596a7a56 3c3859796a56 3c385a697956
3c385a7a6956 3c387c596a56 3c387c5a6956 3c59356a6836 3c59586a7a36
3c5958796a36 3c5979356a68 3c5a35696836 3c5a58697936 3c5a587a6936
3c5a7a356968 3c7c59356a68 3c7c59586a36 3c7c5a356968 3c7c5a586936
""".split())
D.append("""
347958 347a58 347c58 353468 363458
""".split())
D.append("""
569a79 569c79 56ac7a
""".split())
D.append("""
6778 679c 67ac 7867 9c9a ac9a
""".split())
D.append("""
897867bc 9a8978bc 9c9a89bc ac9a89bc
""".split())
\end{verbatim}
\endgroup
\newpage
\noindent{\large\bfseries Network generator, continued}
\par\smallskip\noindent\texttt{generate.py}\quad Part 2 of 2. Join the blocks in order.
\begingroup\fontsize{9.4}{11.35}\selectfont
\begin{verbatim}
B = """
501480 501440 501400 500480 500440 500400 502490 502450 502410 5812A1 581241
5802A1 580241 580221 521642 521682 521602 522652 522612 5A10A3 5A1083 5A1063
5A00A3 5A0083 5A0063 5A20B3 5A2093 5A2073 5C1184 5C11A4 5C1164 5C0184 5C01A4
410480 410440 410400 411480 411440 411400 412490 412450 412410 4902A1 490241
490221 4912A1 491241 491221 4922B1 492251 492231 4B00A3 4B0083 4B0063 4B10A3
4B1083 4B1063 4B20B3 4B2093 4B2073 330482 330442 330402 332492 332412 3B02A3
3B0243 3B12A3 3B1243 3B1223 241380 241340 241300 240380 240340 240300 242390
242350 242310 261542 261582 261502 262552 262512 150380 150340 150300 151380
151340 151300 152390 152350 152310 070382 070342 070302 072392 072312 050540
050580 050500 052550 052510 E01860 E01820 E01800 E00860 E00820 E00800 E02870
E02830 E02810 E21A22 E21A62 E21A02 E22A32 E22A12 D10860 D10820 D10800 D11860
D11820 D11800 D12870 D12830 D12810 C30862 C30822 C30802 C32872 C32812 C10A20
C10A60 C10A00 C12A30 C12A10 B41760 B41720 B41700 B40760 B40720 B40700 B42770
B42730 B42710 B61922 B61962 B61902 B62932 B62912 A50760 A50720 A50700 A51760
A51720 A51700 A52770 A52730 A52710 970762 970722 970702 972772 972712 950920
950960 950900 952930 952910 841760 841720 841700 840760 840720 840700 842770
842730 842710 850920 850960 850900 852930 852910 761762 761722 761702 760762
760722 760702 762772 762732 762712 670762 670722 670702 672772 672712 661922
661962 661902 662932 662912
""".split()
F = []
F.append("""
W3003 W3021 W3033 W3050 U3103 U3121 U3133 U3150 T3202 T3211 T3232 T3240
i3003 i3021 i3033 i3050 h4003 h4021 h4033 h4050 d3103 d3121 d3133 d3150
c3202 c3211 c3232 c3240 e4103 e4121 e4133 e4150 b0202 b0211 b0232 b0240
""".split())
F.append("""
E3103 E3121 E3133 E3150 C3003 C3021 C3033 C3050 B3202 B3211 B3232 B3240
Q3103 Q3121 Q3133 Q3150 P4103 P4121 P4133 P4150 L3003 L3021 L3033 L3050
K3202 K3211 K3232 K3240 M4003 M4021 M4033 M4050 J0202 J0211 J0232 J0240
""".split())
F.append("""
V3003 V3021 V3033 V3050 S3202 S3211 S3232 S3240 R3103 R3121 R3133 R3150
g3003 g3021 g3033 g3050 f4003 f4021 f4033 f4050 Z3202 Z3211 Z3232 Z3240
Y3103 Y3121 Y3133 Y3150 a4202 a4211 a4232 a4240 X1103 X1121 X1133 X1150
""".split())
F.append("""
D3103 D3121 D3133 D3150 A3202 A3211 A3232 A3240 93003 93021 93033 93050
O3103 O3121 O3133 O3150 N4103 N4121 N4133 N4150 H3202 H3211 H3232 H3240
G3003 G3021 G3033 G3050 I4202 I4211 I4232 I4240 F2003 F2021 F2033 F2050
""".split())
F.append("""
23202 23211 23232 23240 13103 13121 13133 13150 03003 03021 03033 03050
83202 83211 83232 83240 74202 74211 74232 74240 53103 53121 53133 53150
43003 43021 43033 43050 64103 64121 64133 64150 32003 32021 32033 32050
""".split())

def networks():
    for b in B:
        for t in F[int(b[-1])]:
            s = b[:-1] + t
            h = head + ''.join(w[alphabet.index(c)] for w,c in zip(D,s))
            yield bytes.fromhex(h)

if __name__ == '__main__':
    for x in networks():
        print(x.hex())
\end{verbatim}
\endgroup
\newpage
\section{Sorting and isomorphism checks}
\par\smallskip\noindent\texttt{verify.py}\quad Part 1 of 2. Join the blocks in order.
\begingroup\fontsize{9.4}{11.35}\selectfont
\begin{verbatim}
from generate import networks
from collections import defaultdict, Counter
from hashlib import sha256
if not __debug__: raise RuntimeError('Assertions required')
# For bit r of column j use input (r >> j) & 1.
M = (1 << 65536) - 1
X = [(M // ((1 << (1 << j)) + 1)) << (1 << j) for j in range(16)]

def check(s):
    v, d = X[:], [0]*16
    assert len(s) == 60
    for g in s:
        i,j = divmod(g,16)
        assert i < j
        v[i],v[j] = v[i] & v[j], v[i] | v[j]
        d[i] = d[j] = 1 + max(d[i],d[j])
    assert all((a | b) == b for a,b in zip(v,v[1:]))
    return max(d)

# Port 0 is an anonymous input. Gate k has ports 2*k and 2*k+1.
names = {}
def label(t): return names.setdefault(t,len(names)+1)

def graph(s,dual):
    w, p = [0]*16, [None]
    col = [0,0]
    for k,g in enumerate(s,1):
        a,b = divmod(g,16)
        if dual: a,b = b,a
        u,v = w[a],w[b]
        p.append((u,v))
        c = label(tuple(sorted((col[u],col[v]))))
        col.extend([2*c,2*c+1])
        w[a],w[b] = 2*k,2*k+1
    if dual: w.reverse()
    return tuple(col[i] for i in w), w, p, col

def equal(g,h):
    def go(todo,f,r):
        while todo:
            u,v = todo.pop()
            if g[3][u] != h[3][v]: return False
            if u == 0: continue
            i,j = u//2,v//2
            if i in f or j in r:
                if f.get(i) != j or r.get(j) != i: return False
                continue
            f[i],r[j] = j,i
            a,b = g[2][i]
            c,d = h[2][j]
            if a != b and c != d and g[3][a] == h[3][d]:
                if go(todo+[(a,d),(b,c)],f.copy(),r.copy()): return True
            todo.extend([(a,c),(b,d)])
        return len(f) == len(r) == 60
    return go(list(zip(g[1],h[1])),{},{})
\end{verbatim}
\endgroup
\newpage
\noindent{\large\bfseries Sorting and isomorphism checks, continued}
\par\smallskip\noindent\texttt{verify.py}\quad Part 2 of 2. Join the blocks in order.
\begingroup\fontsize{9.4}{11.35}\selectfont
\begin{verbatim}

groups = defaultdict(list)
def find(g):
    for i,other in groups[g[0]]:
        if equal(g,other): return i
    return None

S = list(networks())
assert len(S) == len(set(S)) == 7272
print(sha256(b''.join(S)).hexdigest(), flush=True)
ids, reps, depth = [], {}, {}
for row,s in enumerate(S,1):
    d = check(s)
    g = graph(s,False)
    i = find(g)
    if i is None:
        i = row
        groups[g[0]].append((i,g))
        reps[i],depth[i] = s,d
    assert d == depth[i]
    ids.append(i)
    if row % 1000 == 0: print('checked',row,flush=True)
dual = {i:find(graph(s,True)) for i,s in reps.items()}
assert all(j in reps and dual[j] == i and depth[i] == depth[j]
           for i,j in dual.items())
a = Counter(depth.values())
b = Counter(depth[i] for i,j in dual.items() if i == j)
c = Counter(depth[i] for i,j in dual.items() if i <= j)
print(a,b,c)
assert a == {10:1750,11:1750,12:3500}
assert b == {10:162,11:162}
assert c == {10:956,11:956,12:1750}
print(len(S),len(reps),sum(b.values()),sum(c.values()))
\end{verbatim}
\endgroup
\newpage
\section{Deletion and distinct records}
\noindent\texttt{prune.py}\quad Run alongside \texttt{generate.py} with assertions enabled.
\begingroup\fontsize{9.2}{10.6}\selectfont
\begin{verbatim}
from generate import networks
if not __debug__: raise RuntimeError('Assertions required')
def children(s,n):
    for h in (0,1):  # fixed minimum, then fixed maximum
        for k in range(n):
            w=list(range(n-1))
            w.insert(k,None)
            t=[]
            for a,b in s:
                x,y=w[a],w[b]
                if x is None or y is None:
                    r=y if x is None else x
                    w[a],w[b]=(r,None) if h else (None,r)
                else:
                    w[a],w[b]=min(x,y),max(x,y)
                    t.append((w[a],w[b]))
            assert w.pop(-1 if h else 0) is None and w==list(range(n-1))
            yield t

labels={}
def name(key): return labels.setdefault(key,100+len(labels))
def invariant(s,n):
    w=[0]*n
    f=[]
    for a,b in s:
        k=name(('in',min(w[a],w[b]),max(w[a],w[b])))
        w[a],w[b]=2*k,2*k+1
        f.append(k)
    v=list(range(n))
    table=[]
    for (a,b),k in zip(reversed(s),reversed(f)):
        v[a]=v[b]=name(('out',v[a],v[b]))
        table.append((k,v[a]))
    return tuple(w),tuple(sorted(table))

def columns(n):
    m=(1<<(1<<n))-1
    return [(m//((1<<(1<<j))+1))<<(1<<j) for j in range(n)]
X={n:columns(n) for n in (14,15)}
counts={14:0,15:0}
seen={14:set(),15:set()}
def visit(s,n):
    if len(s)!={14:51,15:56}[n]: return
    counts[n]+=1
    key=invariant(s,n)
    if key in seen[n]: return
    seen[n].add(key)
    x=X[n][:]
    for a,b in s:
        assert 0<=a<b<n
        x[a],x[b]=x[a]&x[b],x[a]|x[b]
    assert all((u&v)==u for u,v in zip(x,x[1:]))
    if n==15:
        for t in children(s,n): visit(t,14)

for row in networks():
    s=[divmod(v,16) for v in row]
    for t in children(s,16): visit(t,15)
for n in (15,14):
    print(n,counts[n],len(seen[n]))
    assert len(seen[n])=={15:11664,14:27464}[n]
\end{verbatim}
\endgroup
\end{document}